\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,courier}
\usepackage[scaled=.9]{helvet}
\usepackage{pict2e}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,needspace,array}
\usepackage{cite}
\newcommand{\MSTitle}{A Deterministic Polynomial-Time Algorithm for the Shortest Even Directed Cycle}
\newcommand{\MSDisplayTitle}{A Deterministic Polynomial-Time Algorithm\\for the Shortest Even Directed Cycle}
\newcommand{\MSShortTitle}{The shortest even directed cycle}
\newcommand{\MSAuthor}{Kazuki Matoya}
\newcommand{\MSOrcid}{0009-0003-6714-827X}
\newcommand{\MSAuthorPage}{https://github.com/tomabou}
\newcommand{\MSDate}{1 January 2027}
\newcommand{\MSRecord}{Preprint}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{sec:verification}
\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}

\setlist{leftmargin=1.6em,topsep=4pt,itemsep=3pt,parsep=1pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cA}{\mathcal A}
\newcommand{\cN}{\mathcal N}
\newcommand{\cR}{\mathcal R}
\newcommand{\cH}{\mathcal H}
\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\lead}[1]{\par\smallskip\noindent{\MSSans\bfseries\color{MSAccent}#1}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\begin{document}
\maketitle
\begin{abstract}
We give a deterministic polynomial-time algorithm that finds a shortest
simple directed cycle of even length or reports that none exists.
In the early 1970s, Younger asked whether one could detect an even
directed cycle in polynomial time. The polynomial-time existence
test announced in 1997 left open how to find a shortest such cycle.
In 2021, Bj\"orklund, Husfeldt and Kaski gave the first polynomial-time
algorithm for this optimization problem. It uses randomness, as does the
faster algorithm of Chen and coauthors (2026). The deterministic case
had remained open since 2021.
We encode odd permutations by marking inversions in characteristic two.
After multiplication by a determinant, all the marked minors share a
single $h\times h$ matrix on any $h$ free coordinates. This lets us apply
the common-center theorem for weighted Edmonds' problem. In Lean 4 we
verify correctness and polynomial bounds on the operation count and
intermediate bit lengths for the same execution on every input.
\end{abstract}
\MSGuide{Section~\ref{sec:reduction} explains why the answer is a simple cycle.
Sections~\ref{sec:chart} and~\ref{sec:frame} give the two algebraic constructions.
Section~\ref{sec:search} identifies the part of the common-center theorem used here.}

\section{The problem and the result}\label{sec:intro}
A shortest odd directed cycle is easy to find. Make two copies of each
vertex, one for each parity. For every arc $u\to v$ add the arcs
$(u,b)\to(v,1-b)$ for $b=0,1$. The distance from $(s,0)$ to $(s,1)$
is the length of a shortest odd closed walk from $s$ back to itself,
since every step flips the parity bit. Run breadth-first search from
each $(s,0)$ and retain a path attaining the smallest finite distance.
If no such path exists, there is no odd cycle. On an $n$-vertex
graph given by its adjacency matrix, the $n$ searches take $O(n^3)$
time in total.

Why is the shortest walk over all starting vertices a simple cycle?
An extra visit to a vertex splits the walk into two shorter closed walks
of positive length. One must be odd, contradicting minimality~\cite{BHK}.
For even length both pieces can be odd. In a directed triangle, the
shortest positive even closed walk goes twice around the triangle, yet
there is no even cycle.

We require all vertices before the final return to be distinct. Opposite
arcs form a cycle of length two. Loops are allowed in the input and
cannot occur in an even simple cycle.

\begin{theorem}\label{thm:main}
There are a deterministic program $p$ and an integer $c$ with the following
property. On input $n\ge 0$ and a Boolean $n\times n$ adjacency matrix,
$p$ outputs the adjacency matrix of a shortest even simple directed cycle
if one exists, and the all-zero matrix otherwise. Its execution takes at
most $(n+2)^c$ unit operations. The same bound holds for the bit length of
every numerical operand and result in the rational realization of this
execution.
\end{theorem}

We count elementary field arithmetic and zero tests, integer and index
arithmetic, scalar comparisons, individual array accesses and elementary
control operations. Section~\ref{sec:cost} gives the precise model. The
constants are very large. The result concerns polynomial time with no
claim of a useful numerical exponent.

\subsection{Related work}

For undirected graphs, Yuster and Zwick~\cite{YZ} gave an $O(n^2)$
algorithm for finding a shortest even cycle. In directed graphs, the existence
question posed by Younger~\cite{Younger} in the early 1970s took over two decades
to settle. Robertson, Seymour and Thomas~\cite{RST} and, independently,
McCuaig~\cite{McC} obtained a polynomial-time test via the structure
of bipartite graphs admitting a Pfaffian orientation. They announced
their results jointly in 1997~\cite{MRST}.

\medskip\noindent
\begin{minipage}[c]{.75\linewidth}
Given an existence test, we can recover \emph{some} even cycle by
trying to delete arcs one at a time and keeping each deletion that
leaves an even cycle. In the graph shown here, the pairs $1,2$ and
$3,4$ each form a shortest cycle.
Deleting $2\to1$ and then $4\to3$ preserves existence at both steps.
Only the cycle of length four remains. Section~\ref{sec:update} uses
deletion with a stronger test that preserves the minimum length.
\end{minipage}\hfill
\begin{minipage}[c]{.22\linewidth}
\centering\setlength{\unitlength}{1pt}
\begin{picture}(86,64)
\color{MSInk}\small
\put(13,54){\circle{16}}\put(13,54){\makebox(0,0){$1$}}
\put(73,54){\circle{16}}\put(73,54){\makebox(0,0){$2$}}
\put(73,10){\circle{16}}\put(73,10){\makebox(0,0){$3$}}
\put(13,10){\circle{16}}\put(13,10){\makebox(0,0){$4$}}
\linethickness{.6pt}
\put(23,51){\vector(1,0){40}}\put(73,44){\vector(0,-1){24}}
\put(63,13){\vector(-1,0){40}}\put(13,20){\vector(0,1){24}}
\color{MSAccent}\linethickness{.9pt}
\put(63,57){\vector(-1,0){40}}\put(23,7){\vector(1,0){40}}
\end{picture}
\end{minipage}\par

\medskip
In 2021, Bj\"orklund, Husfeldt and Kaski~\cite{BHK} gave the first
polynomial-time algorithm for the shortest even directed cycle.
Building on the cycle-cover characterization of Vazirani and
Yannakakis~\cite{VY}, they separated permutations by sign using the
permanent and determinant over a ring of characteristic four.
Their randomized algorithm computes the length in
$\widetilde O(n^{\omega+3})$ time and finds a cycle attaining it in
$\widetilde O(n^{\omega+4})$ time. In 2026, Chen, Cui, Li, Miao and
Wang~\cite{Chen} improved these bounds to $\widetilde O(n^{\omega+1})$
and $\widetilde O(n^4)$, respectively. Here $\omega$ is an admissible
exponent for square matrix multiplication and $\widetilde O$ suppresses
polylogarithmic factors.

\subsection{Where randomness enters}

Chen and coauthors can evaluate the sum of odd-permutation monomials
and all its first derivatives \emph{deterministically} in $O(n^\omega)$
field operations in characteristic two~\cite{Chen}. Their graph algorithm
still chooses random values for the arc variables. To see why, give
each arc $i\to j$ the label $z x_{ij}$ and each fixed point the label
one. Sum the products of labels over odd permutations whose moved
points follow arcs. If the sum is nonzero, the smallest exponent of $z$
with nonzero coefficient is the minimum length by
Section~\ref{sec:reduction}. In our example the coefficient of $z^2$ is
\[
                  x_{12}x_{21}+x_{34}x_{43}.
\]
Setting every $x_{ij}$ to one makes the two terms cancel in
characteristic two. The four-cycle still contributes $z^4$, so the
apparent minimum rises from two to four. Independent uniform substitutions for the $x_{ij}$
over a sufficiently large finite field preserve the minimum with high
probability.

We use the inversion identity of~\cite{Chen} and keep the arc variables
distinct. Giving each nonloop arc weight one turns the length question into
minimization over monomials with nonzero coefficients.

\lead{Our approach.} The common-center method of~\cite{Matoya} optimizes monomial weight in
determinants of matrix pencils with bounded coefficient rank. Its search
theorem needs a description of the coefficients on any $h$ free
coordinates using a number of parameters bounded in terms of $h$ alone.
The number of marked minors grows with $n$, so treating them separately
would lose this bound. We show that a single update of one adjugate
suffices for all the minors. To initialize the search we also retain the
marked entries in a separate matrix, since the sum of the two matrix
blocks does not determine them.

\newpage
\section{From cycles to a weight minimum}\label{sec:reduction}
Let $G$ have vertex set $[n]=\{1,\ldots,n\}$. A permutation $\sigma$ is
allowed if $i\to\sigma(i)$ is an arc for every moved point $i$.
Write $L(G)$ for the length of a shortest even simple directed cycle,
with value $n+1$ in its absence.

\begin{lemma}\label{lem:odd}
The minimum of $n+1$ and the support sizes of all allowed odd
permutations equals $L(G)$. Each minimizing odd permutation is a single
nontrivial cycle on its support.
\end{lemma}
\begin{proof}
A cycle of length $a$ has sign $(-1)^{a-1}$. An odd permutation has an
even cycle in its disjoint cycle decomposition. That cycle follows
allowed arcs and has size at most the size of the support. Conversely,
extending an even cycle by fixed points gives an allowed odd permutation.
In a minimizing odd permutation the even cycle uses every moved point.
\end{proof}

Work in characteristic two. For a matrix $M$ write $E_{ia}$ for a
matrix unit and set
\[
 D_{ia,jb}(M)=
 \sum_{\epsilon,\delta\in\{0,1\}}
       \det(M+\epsilon E_{ia}+\delta E_{jb})
 \qquad(i<j,\ b<a).
\]
Multilinearity cancels the terms missing either marked increment. Hence
$D_{ia,jb}$ is the determinant after deleting rows $i,j$ and columns
$a,b$, with the empty determinant equal to one. Define
\begin{equation}\label{eq:H}
 H(X,M)=\sum_{i<j,\,b<a}X_{ia}X_{jb}D_{ia,jb}(M).
\end{equation}
For two independent matrices $X,Y$ of variables put
\begin{equation}\label{eq:F}
 M=X+Y,\qquad F(X,Y)=\det(M) H(X,M).
\end{equation}

\begin{lemma}[Inversion count]\label{lem:inv}
In characteristic two,
\[
 H(X,X)=\sum_{\sgn(\sigma)=-1}\ \prod_i X_{i,\sigma(i)} .
\]
\end{lemma}
\begin{proof}
In the determinant expansion the sign is one in the ground field. The
summand of~\eqref{eq:H} contributes the monomial of $\sigma$ exactly
when $\sigma(i)=a$ and $\sigma(j)=b$. Thus its total coefficient is
the number of inversions of $\sigma$ reduced modulo two. Different
permutations give different monomials since the variable in each row
records its column.
\end{proof}

Assign weight zero to the diagonal of $X$, weight one to $X_{ij}$
for an off-diagonal arc, and weight $n+1$ to every other label,
including all of $Y$. Write $w$ for this vector of $m=2n^2$ weights.
For a nonzero polynomial $P$ let
$\mu_P(w)=\min_{\alpha\in\supp P}w\cdot\alpha$.

\begin{proposition}\label{prop:min}
For $n\ge2$, $F$ is nonzero, has coefficients in $\F_2$, and satisfies
\[
                 L(G)=\min\{n+1,\mu_F(w)\}.
\]
Its individual degrees are at most two.
\end{proposition}
\begin{proof}
At $Y=0$ the transposition of vertices $1,2$ contributes to $H(X,X)$,
and $\det X$ contains its diagonal product. Their product is nonzero
over the polynomial domain. Terms involving $Y$ have weight at least
$n+1$. At $Y=0$ the initial form of $\det X$ at minimum weight is
the diagonal product alone. Multiplication by it preserves distinctness
of the lightest monomials of $H(X,X)$, and all other determinant terms
have positive weight. Below $n+1$ the monomials of
Lemma~\ref{lem:inv} are exactly the allowed odd permutations with their
support sizes as weights. Apply Lemma~\ref{lem:odd}. Finally a marked
entry lies in a deleted row, so $H(X,X+Y)$ and $\det(X+Y)$ are each
multiaffine in the labels. All coefficients arise from sums and
products of zeros and ones.
\end{proof}

For example, two disjoint directed triangles give an even-length
collection of cycles. Their product permutation is even and contributes
zero to the inversion sum. Lemma~\ref{lem:odd} excludes every false
positive from a collection of odd cycles, regardless of their number.

\section{A common matrix for all the marked minors}\label{sec:chart}

For the rest of the proof use the uniform individual degree bound $d=4$.
It also covers the auxiliary polynomial in Section~\ref{sec:frame}.
We first derive the representation required at all weights, including
on partly specialized sets of coordinates.

\subsection{The adjugate identity}

Define the scalar
\[
 \cA(B,Q)=\sum_{i<j,\,b<a}B_{ia}B_{jb}
             (Q_{ai}Q_{bj}+Q_{aj}Q_{bi}).
\]
Jacobi's complementary-minor identity in characteristic two gives
\begin{equation}\label{eq:jacobi}
     F(X,Y)=\cA(X,\adj(X+Y)).
\end{equation}
For completeness, $D_{ia,jb}$ is the determinant of $M$ with rows
$i,j$ replaced by the unit rows $e_a^\top,e_b^\top$. Multiply that
determinant by $\det M$ and expand row $i$ using
\[
          (\det M)e_a^\top=\sum_k(\adj M)_{ak}M_{k,*}.
\]
All terms except $k=i,j$ have repeated rows. The first remaining term is
$(\adj M)_{ai}(\adj M)_{bj}$. The other interchanges two rows and gives
$(\adj M)_{aj}(\adj M)_{bi}$ in characteristic two. This also proves
the identity when $M$ is singular.

\subsection{A bounded number of variables}

Consider a scaled polynomial $P(z)=c F(\xi\odot z)$ over an extension
field, where $\odot$ denotes coordinatewise multiplication. Here $\xi$
denotes scalars, for example powers of an indeterminate. At a center
$\theta$ write $B=X(\xi\odot\theta)$ and $M=B+Y(\xi\odot\theta)$.
Free an ordered block $S$ of $h$ distinct labels by adding $y_p$ to
coordinate $p$ in the block. Denote the resulting increments of the two
matrices by $\Delta_X,\Delta_Y$. Each label changes one entry of $M$,
even if two labels change the same entry. Thus
\[
 \Delta=\Delta_X+\Delta_Y=U D V,\qquad D=\diag(y_1,\ldots,y_h),
\]
where column $p$ of $U$ is the scaled unit column at the affected row
and row $p$ of $V$ is the unit row at the affected column.

Suppose first that $M$ is invertible. Put $R=M^{-1}$, $W=RU$,
$T=VW$ and $K=I_h+TD$. Factoring $M$ from $M+\Delta$ in
\eqref{eq:jacobi} gives
\begin{equation}\label{eq:normal}
 P(\theta+y_S)=c\,(\det M)^2
    \cA\big(B+\Delta_X,\,\adj(I_n+WDV)R\big).
\end{equation}
The second argument in this expression has the polynomial formula
\begin{equation}\label{eq:update}
  \adj(I_n+WDV)R=(\det K)R-WD(\adj K)VR .
\end{equation}
Indeed $\det(I_n+WDV)=\det K$, and $(I_n+WDV)WD=WDK$.
Left multiplication by $I_n+WDV$ therefore takes both sides to
$(\det K)R$. We can cancel over the polynomial ring by multiplying
by the adjugate, since $\det K$ has constant term one. No inverse of a
displaced matrix is required. Formula~\eqref{eq:update} itself holds
for arbitrary $R$.

Define two lists of polynomials
\[
 \beta=(1,y_1,\ldots,y_h),\qquad
 \rho=\big(\det K,\ ((D\adj K)_{pq})_{p,q=1}^h\big).
\]
Every entry of $B+\Delta_X$ is a scalar linear combination of $\beta$.
By~\eqref{eq:update} each entry of the second matrix is a scalar linear
combination of the \emph{same} list $\rho$. Its coefficients at $a,i$ are
$R_{ai}$ and $-W_{ap}(VR)_{qi}$.

\begin{proposition}[Common parameters]\label{prop:chart}
With
\[
 p(h)=1+h^2+(1+h)^2(1+h^2)^2,\qquad b(h)=2+2h,
\]
the coefficients in $y$ of~\eqref{eq:normal} are values of fixed
integer polynomials of degree at most $b(h)$ in $p(h)$ parameters.
The polynomials depend only on $h$ and the coefficient position.
\end{proposition}
\begin{proof}
Distribute the products in $\cA$ and sum all coefficients of a fixed
ordered quadruple of list indices. This gives
\begin{equation}\label{eq:model}
       \lambda\sum_{u,v,p,q} A_{uvpq}\,\beta_u\beta_v\rho_p\rho_q,
       \qquad \lambda=c(\det M)^2.
\end{equation}
The parameters are $\lambda$, the $h^2$ entries of $T$, and the
$(1+h)^2(1+h^2)^2$ entries of $A$. All sums involving indices of
the original $n\times n$ matrix are inside these coefficients.
The entries of $\rho$ have degree at most $h$ in $T$. The two factors
$\lambda,A_{uvpq}$ give the other two degrees. Determinants and
adjugates here have integral polynomial formulas.
\end{proof}

\subsection{Equations and specialized observations}

Two consequences of the parameter count will be used. One requires the
same equations for all centers. The other allows different coefficient
polynomials after each specialization, with uniform degree and count.

Put $\cR(h)=(3+4h)^8$ and $\ell_h=\cR(h)+1$. Then
\begin{equation}\label{eq:count}
               \binom{p(h)+b(h)\ell_h}{p(h)}<2^{\ell_h}.
\end{equation}
Indeed, for $a=3+4h$, expansion gives $p+b\le a^6$ and $15p\le a^7$.
Thus $p+b\ell_h\le a^{15}$ and the left side is at most
$a^{15p}\le 2^{15ap}\le 2^{a^8}$. Fix
\[
          s=128,\qquad \ell=\ell_s\le 2^s .
\]
All choices depending only on $s,d$ are uniform constants in the algorithm.
In particular, no coefficient vector indexed by the full set of input
labels has to be expanded to choose them.

For a polynomial $P$ of individual degree at most $d$ let
$\cH_S(P;\theta)$ be the vector of coefficients of $P(\theta+y_S)$
in the box $\{0,\ldots,d\}^S$.

\begin{lemma}[Universal equations]\label{lem:fixed}
For any $\ell$ distinct coefficient positions on an $s$-block there is a
nonzero homogeneous multiaffine polynomial $f$ supported on those
positions, of degree between $1$ and $\ell$, which vanishes on
$\cH_S(P;\theta)$ for every scaled $F$ and every center. Its integer
coefficients can be fixed independently of the graph and it stays
nonzero in characteristic two.
\end{lemma}
\begin{proof}
Substitute~\eqref{eq:model} into all $2^\ell$ squarefree products of
the selected positions. These have degree at most $b(s)\ell$ in
$p(s)$ parameters. Inequality~\eqref{eq:count} gives a nontrivial
linear dependence over $\Q$. Separate powers of the free parameter
$\lambda$ to retain a nonzero homogeneous part. Its degree is positive
since a nonzero constant cannot vanish. Clear denominators and divide
by the gcd of the coefficients. The identity holds over $\Z$ and the
primitive polynomial is nonzero modulo every prime.

For singular centers, regard $\theta$ as indeterminates. If $P=0$,
homogeneity gives the assertion. Otherwise $P(\theta)$ is nonzero in
the fraction field, hence so is $\det M$ by~\eqref{eq:F}. Apply
Proposition~\ref{prop:chart} there. The resulting equation is a
polynomial identity in $\theta$ and specializes everywhere.
\end{proof}

\begin{lemma}[Rows after specialization]\label{lem:rows}
Let $k_0$ be an infinite field of characteristic two, and allow extension
coefficients for a scaled $F$ and the center, including independent
indeterminates for some free coordinates. For each $h$-block the vector
$\cH_S(P;\theta)$ has a presentation by $p(h)$ parameters over that
extension with coefficient polynomials over $k_0$ of degree at most
$b(h)$. The estimate~\eqref{eq:count} holds for this presentation.
\end{lemma}
\begin{proof}
If the whole restriction $P(\theta+y_S)$ is zero, take the zero
polynomials. Otherwise it is nonzero at some $v\in k_0^h$ by the
univariate root bound applied successively. At $\theta+v_S$ the
determinant is nonzero. Use Proposition~\ref{prop:chart} there and
substitute $y-v$ back into the resulting polynomial. Taking each
coefficient is a $k_0$-linear combination of coefficient polynomials,
which preserves their degree bound. The count is unchanged. This is an
existence argument about the exact coefficients. The search does not
compute $v$ or any of these parameters.
\end{proof}

\section{Information stored at a center}\label{sec:regular}
We state the parts of the common-center construction we need, using
the notation of~\cite[Sections 2--6]{Matoya}. Work over
$k=\F_2(\zeta)$ with a second indeterminate $t$ for weights.
For an integer weight vector $u$ let
\begin{equation}\label{eq:normalized}
 \mu=\mu_F(u),\qquad
 G_u(t,z)=t^{-\mu}F((t^{u_i}z_i)_i).
\end{equation}
All coefficient orders are nonnegative and some coefficient has order
zero. The valuation $\nu$ of a polynomial in independent indeterminates
is the least $t$-order of its coefficients, with $\nu(0)=+\infty$.
Fractional orders can equivalently be tested by replacing $t$ by a power
of a fresh variable. The exact polynomial $G_u$ is used in proofs.
A precision $P$ stands for the layers of orders $0,\ldots,P-1$.

\subsection{Regularity and existence}

At a numerical point $x\in k^m$ retain $\mu$, $P$, $x$, and the
coefficients
\[
        [y^\alpha]G_u(t,x+y)\pmod {t^P},
        \qquad |\supp\alpha|\le s .
\]
There are $\sum_{i\le s}\binom mi d^i$ such positions with exponents at
most $d$. Assume $m>s$, as will be arranged by padding. Write
$H_S(z)=\cH_S(G_u;z)$ and denote translation of a coefficient vector by
$\tau(v)$, so $(\tau(v)H)_\alpha=[y^\alpha]\sum_\beta H_\beta(y+v)^\beta$.
The inverse is $\tau(-v)$.

Order each block by its labels. Fix one equation from
Lemma~\ref{lem:fixed} for each $\ell$-subset of positions and use
that same family on all ordered blocks. For each $f$ take $v$ on $S$ and a
fresh independent variable $U_\alpha$ at every coefficient position.
For $0<q\le P$ put
\begin{align}
 E_f(z;v,U)&=f\big(\tau(v)(H_S(z)+t^qU)\big), \nonumber\\
 e_f&=\nu E_f,\qquad
 g_f(z;v,U)=\overline{t^{-e_f}E_f(z;v,U)}. \label{eq:noise}
\end{align}
The bar denotes the residue. The reference order $e_f$ is taken with
$z$ indeterminate. A point is regular at this level and block if it
attains every reference order and the matrix of coefficient rows of
the differentials $\mathrm d_U g_f$, expanded in $v,U$, has independent
columns on $\supp\alpha=S$. Translation in $v$ is included in the
tests. We require regularity for the blocks and levels used below.
Our definition omits the extra condition $G_u(0,x)\ne0$ in the
definition of a good point in~\cite[Section 3]{Matoya}.
The evaluator below uses only the orders and column ranks.
We store $\mu$ separately and compute its increments by singleton
probes in Section~\ref{sec:update}. Neither step needs the leading
value to be nonzero at the stored center.

\begin{lemma}[Regularity, {\cite[Section 3]{Matoya}}]\label{lem:open}
The regularity conditions hold on a nonempty open set. They can be
tested on any lift of the stored coefficients to precision $P$, once
the reference orders are known.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:fixed}, the term of noise degree zero is identically
zero, including after translation. The highest noise component shows
$e_f\le q\deg f$. Setting $v=0$ preserves $e_f$ since the general
expression is obtained by translating $z$ on $S$ and applying $\tau(v)$
to $U$, both invertible integral changes. Hence at $v=0$ the residue is
a nonconstant multiaffine polynomial in the selected noise variables.
At least one ordinary first derivative is nonzero in any characteristic.

The common kernel $W(z)$ of the coefficient rows has dimension less
than $\ell$. Otherwise projection onto some $\ell$ positions would be
surjective, contradicting the nonzero row supported on those positions.
Furthermore $W(z+r_S)=\tau(r)W(z)$ for independent $r$, by composition
of translations in~\eqref{eq:noise} and differentiation in $U$.

Identify a vector on the box with its polynomial in the $s$ variables
$y$. On any space of dimension less than $2^s$, generic translation
followed by deletion of full-support coefficients is injective.
Indeed, a failure gives a nonzero polynomial in the space over the
rational function field of $r$ vanishing on each $y_i=r_i$.
Choose two independent values for each $r_i$ and specialize $r$ to
each vertex of this cube. Evaluate the resulting $2^s$ polynomials
on all vertices. Each row vanishes except at its complementary vertex,
where the independent coordinates give a nonzero evaluation. This
contradicts the dimension bound. Apply this argument to $W(z)$, use
the translation identity and undo $z\mapsto z+r_S$. There is no
nonzero kernel vector supported on the full-support positions.

The nonzero coefficients and minors give open conditions. Finitely
many suffice. In fact $e_f$ is a lower envelope of lines with integer
intercepts and slopes in $\{1,\ldots,\ell\}$ indexed by noise degree.
Between consecutive possible crossings the leading components are
fixed. It suffices to use the positive endpoints and one point per
interval, with denominators bounded in terms of $\ell$. Finally changing
a lift by $t^P C$ replaces $U$ by $U+t^{P-q}C$. This integral translation
and its inverse preserve orders, and their reductions preserve the
common differential kernel. This includes $q=P$.
\end{proof}

The program uses the finite schedule of~\cite{Library}. In integer
coordinates it stretches $t\mapsto t^b$ and tests precision $j$, for
$0<j\le bP$ and $j$ at most a fixed constant times the maximum precision.
This includes the required rational samples $q=j/b$. For $b\ge j$ the
stored layers below $j$ depend only on the constant layer. Such
denominators can be clipped to $j$. The number of scheduled tests per
block is polynomial. At a regular center the attained orders are read
by scanning the lifted expressions.

\subsection{Evaluation from the stored coefficients}

We recall why the table supplies a polynomial-time evaluator,
as in~\cite[Proposition 4.1]{Matoya}. For a coordinate $i\notin S$
consider $h(z)=H_S(x+ze_i)\bmod t^P$ with the polynomial lift of
orders $0,\ldots,P-1$. Only entries $[t^l z^a]h_\alpha$ with $a>0$
and $\supp\alpha=S$ can be missing. Initialize the unknown entries
to zero, obtaining $B(z)$. Process pairs $(l,a)$ in decreasing order
of $\rho=(P-l)/a$, breaking ties by increasing $a$. At a given pair
the error
\[
            V(A)=\overline{t^{-P}(B(t^\rho A)-h(t^\rho A))}
\]
exists and has no terms of degree less than $a$ in $A$. This follows
from the ordering and correctness of preceding pairs. Its coefficients
are supported on the missing positions.

At level $q=P$ insert $B(t^\rho A)$ in~\eqref{eq:noise}, normalize and
reduce. The result is the residue computed at $h(0)$ with noise
$U+V(A)$. Indeed the normalized expression for $h(z)$ is integral by
the global lower bound and the change of lift in
Lemma~\ref{lem:open}. Substitution of $t^\rho A$ reduces $z$ to zero.
The additional error translates the noise. Taking $[A^a]$ now gives
the differential applied to $[A^a]V$. Products of two errors cannot
contribute. Independent full-support columns give a unique solution
of this linear system. Subtract it from the entries being repaired.
One extracts the required order in the full expression on the
chosen lift, even if that order exceeds the stored precision.

This recovers one external coordinate. Blocks containing this
coordinate are translated directly, and smaller tables are obtained
by projection. For a target $z$ try $x+\lambda\sum_{j\le i}(z_j-x_j)e_j$.
At each intermediate table test full column rank at the original
orders, discarding the trial before proceeding if this fails.
At $\lambda=0$ every required nonvanishing has a witness. Their product has polynomial
degree in $\lambda$, since each true layer has degree at most $md$,
all tests and minors have bounded size, and the number of tests is
polynomial in $m,P$. A grid exceeding this degree by $md+1$ leaves
enough successful trials for interpolation at $\lambda=1$. Interpolation
on $d+1$ nodes per additional free variable supplies any bounded-size
restriction or coefficient table. This evaluation uses only the fixed
input table of the current search.

\section{Initialization with two independent matrices}\label{sec:frame}

At $u=0$ the exact polynomial is $F$. For each equation in
\eqref{eq:noise} the order is $q$ times the least occupied noise
degree. Thus it suffices to find regularity at the single level one.
A common nonzero scalar multiplying a block table multiplies the
component of noise degree $j$ by its $(\deg f-j)$th power, by
homogeneity. Taking the differential preserves this factor. Consequently
the same orders and rank tests apply after dropping a nonzero scalar.

With $B,R$ now independent $n\times n$ matrices, introduce the
polynomial in the displacements
\begin{equation}\label{eq:frame}
 \cN_{B,R}(\Delta_X,\Delta_Y)=
 \cA\big(B+\Delta_X,\,\adj(I_n+R(\Delta_X+\Delta_Y))R\big).
\end{equation}
If $R$ is invertible, at the center $(X,Y)=(B,R^{-1}-B)$ we have
\[
 F(B+\Delta_X,R^{-1}-B+\Delta_Y)
       =\det(R^{-1})^2\cN_{B,R}(\Delta_X,\Delta_Y).
\]
Every center with $X+Y$ invertible is obtained this way. Formula
\eqref{eq:frame} remains polynomial when $R$ is singular. In particular
the search can evaluate it everywhere.

\begin{lemma}\label{lem:degree}
Every displacement has individual degree at most four in
$\cN_{B,R}$. On any $h$-block each coefficient has total degree
at most $6b(h)$ in the entries of $B,R$.
\end{lemma}
\begin{proof}
Each displacement affects just one column of $I_n+R(\Delta_X+\Delta_Y)$,
so each adjugate entry is affine in it. Two adjugate entries and two
outer entries suffice. To bound the degree in the frame entries use
\eqref{eq:update} directly with unscaled $U,V$. In~\eqref{eq:model}
set $\lambda=1$. The entries of $T$ have degree at most one.
The coefficients of $\beta$ have degree at most one and those of
$\rho$ in the entry expansions have degree at most two, by the formulas
following~\eqref{eq:update}. Thus each collected entry of $A$ has degree
at most $1+1+2+2=6$. Apply Proposition~\ref{prop:chart} to the decoder.
\end{proof}

\begin{proposition}\label{prop:start}
A deterministic polynomial-time procedure constructs a regular initial
center and its stored table using elementary operations over $k$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:open} gives a regular point with $\det(X+Y)\ne0$,
since the determinant is a nonzero polynomial and $k$ is infinite.
It gives an invertible frame witnessing feasibility of every block.
This point serves only as a witness.

Fix a block and its true orders. Lower coefficients vanish on
invertible frames by homogeneity, hence everywhere by polynomiality.
At a passing frame select one nonzero coefficient at each prescribed
order and one nonzero full column minor. Their product witnesses
the test wherever it is nonzero. By Lemma~\ref{lem:degree} its degree
is bounded by a constant $D$ depending only on the equations and
$s,d$. Each entry has degree at most $6b(s)\ell$ and the minor has
size $d^s$. The determinant of $R$ will be treated separately.
Use a grid of size greater than $n+(m^s+1)D$.

\lead{Finding the orders.}
Any nonzero polynomial of degree at most $D$ is nonzero at a vector
with at most $D$ nonzero entries, each chosen from the grid. Keep the variables of
one nonzero monomial, set all others to zero, and apply the grid
bound. Join each such candidate frame by a line to $(0,I_n)$ and
test the grid points on the line. A regular candidate exists by the
preceding witness argument. Its nonvanishing polynomial is nonzero
at one endpoint, while $\det R$ is nonzero at the other. The product
has degree at most $D+n$ on that line. Some tested frame is therefore
regular and invertible. Scan the invertible trials for the least
occupied noise degree for each equation. No trial can beat the generic
minimum, by the change of frame and homogeneity. A regular trial
attains it. This finds the orders without knowing the witnesses.

\lead{Meeting all blocks.}
Fix the frame coordinates in sequence, maintaining that each block
separately has a completion passing its test. After fixing a prefix,
feasibility for one block is tested by trying completions with at most
$D$ further nonzero grid entries. The same monomial argument applies
after substitution of the prefix. For each block take a witness at
one feasible completion. As a polynomial of the next coordinate
with the other entries of that completion fixed, it excludes at most
$D$ grid values. The grid size allows a common next choice across all
blocks. Trying values in order therefore succeeds. This step permits
singular $R$. Finally join the resulting frame to $(0,I_n)$ again.
The product of witnesses over all blocks times $\det R$ is a nonzero
univariate polynomial of degree at most $m^s D+n$, so a grid search
gives a regular invertible frame.

Recover the center $(B,R^{-1}-B)$. As at later updates, use this
single successful point to choose witnesses and replace its coordinates
by grid values preserving them, as described in Section~\ref{sec:update}.
Evaluate~\eqref{eq:F} at the resulting center on bounded displacement
grids and interpolate the required coefficients. Higher $t$-layers are zero. The numbers of blocks,
supports of size at most $D$ and tested grid assignments are
polynomial in $m,n$ for fixed $D,s$. The evaluations in~\eqref{eq:F}
and~\eqref{eq:frame} use polynomially many determinants, including
row replacements for the adjugate. Their scalar implementation is
described in Section~\ref{sec:cost}.
\end{proof}

\section{Reusing the common-center search}\label{sec:search}

We specify the search result used here and check the hypotheses that
depend on the input polynomial. The search and its analysis are from
\cite[Sections 5--11]{Matoya} and the polynomial interfaces
of~\cite{Library}. In particular the argument below does not require
a bounded-rank determinantal representation of $F$.

For an observation set $A$, define
\[
 Z_A(z)=(z_A,H_A(z)),\qquad r(h)=h+(d+1)^h,\quad h=|A|.
\]
An observation includes the raw coordinates because a change of weight
uses a substitution in a raw variable. A chart based at $x$ with free
set $J$ is $x+y_J$, with the coordinates of $y_J$ independent.
The sets $A$ and $J$ may differ. For an integral tuple $Z$,
a polynomial test $f$ over $k(t)$ and a rational level $q$, put
\begin{equation}\label{eq:metric}
        n_q^Z(f)=\nu f(Z+t^q U), \qquad 0\le q\le P ,
\end{equation}
where $U$ is fresh noise. Test coefficients are independent of the
free variables and noise. Integral translation of $U$ proves that
these values depend only on $Z$ modulo $t^P$.

\begin{proposition}[Common-center search for the present tables]\label{prop:search}
Suppose $d<P\le 2(md+1)$ and the regular table of Section~\ref{sec:regular}
is available. In deterministic polynomial time one obtains a point $x$
such that for every $|A|\le s+1$ there exists $J_A$, $|J_A|\le r(|A|)$,
satisfying
\begin{equation}\label{eq:goal}
    n_P^{Z_A(x+y_{J_A})}(f)= n_P^{Z_A(z)}(f)
                         \quad\text{for every test } f .
\end{equation}
On the right all coordinates of $z$ are independent.
\end{proposition}

\begin{proof}
We use the comparison argument in the proof of
\cite[Theorem 6.1]{Matoya}. We check its hypotheses through the
polynomial interfaces of~\cite{Library}, since the stated theorem
in~\cite{Matoya} concerns normalized determinants and imposes additional
conditions on the starting point.

\lead{Input to the search.}
The input is an integral polynomial tuple to precision $P$, an
evaluator on bounded charts, and testable open conditions holding at
the starting point. Integrality and the individual degree bound follow
from~\eqref{eq:normalized} and Proposition~\ref{prop:min}.
The true normalized polynomial gives an exact lift. Its translates
satisfy Lemma~\ref{lem:fixed}. Section~\ref{sec:regular} supplies the
evaluator and the open conditions. For each block and sample one may
fix the first nonzero coefficient and full-rank minor at the starting
point and require them to stay nonzero. These choices have polynomial
degree bounds, even though the evaluator itself uses branching.

\lead{Scores and bounded tests.}
For clarity we recall the comparison used by the search.
For observations of size $h$ use
\[
 B(h)=r(h)!\,d^{r(h)-1},\qquad L(h)=\max\{\ell,B(h)\}.
\]
Use the monomials of degree at most $L(h)$ in $r(h)$ placeholders.
Form their coefficient rows after substitution of the observed tuple
plus $t^P U$, expanding in the chart variables and $U$. The score
is the minimum order of a full row minor. The pure noise columns give
an upper bound $P\sum_{|\alpha|\le L(h)}|\alpha|$. A minimum-order
minor normalizes this matrix to an integral matrix with identity pivot
columns, by Cramer's rule. On nested charts the score cannot increase
under enlargement. Equal scores mean equality of test values through
degree $L(h)$. A state is terminal if enlarging any free set by up to
the prescribed search width gives no strict score decrease.

The sparse specialization and residue argument of
\cite[Section 5]{Matoya} applies to any such tuple of individual
degrees at most $d$. Its count uses
$(1+dB)^{r-1}<\binom{B+r}{r}$ for $B=r!d^{r-1}$. It supplies a
specialization retaining at most $r$ free coordinates and shows that
the comparison through degree $B$ on nested charts extends to all
degrees. The identity
\[
 n_{q'}^Z(f)=\min_\alpha\big\{q'|\alpha|+n_q^Z(D^\alpha f)\big\},
              \qquad q'\le q ,
\]
with Hasse derivatives $D^\alpha$, extends equality to lower levels.
Expand in fresh noise of order $q'$ and absorb the order-$q$ noise
by integral translation. For fractional levels one can use a field
$k(\pi)$ with $\pi^b=t$, where $b$ clears the denominators and $\nu(\pi)=1/b$.

\lead{The dependence on the matrix model.}
In the proof of the representatives lemma in
\cite[Section 10, \emph{Reducing the dimension of representatives}]{Matoya},
a partly specialized reference chart on $h$ labels requires a
multiaffine dependence on any $\cR(h)+1$ exact noise-free coefficient
positions. Lemma~\ref{lem:rows} and~\eqref{eq:count} give this even on
singular charts. The parameters may involve free chart variables.
The coefficient polynomials are over the infinite scalar field
$k(t)$ or the extension $k(\pi)$ used in the comparison.
Thus the dependence is over that field. With fewer positions the
dimension bound is immediate. This step uses the exact lift and
is independent of the order to which the numerical table has been
computed.

Normalize each dependence at the noisy tuple to order zero. Its
reduction is nonzero, multiaffine in the selected noise variables
and zero at zero noise on the exact lift. Its gradient gives a nonzero
row on those positions. By projection the common kernel has dimension
at most $\cR(h)$. The representatives lemma provides a single space
of dimension at most $\binom{\cR(h)+D}{D}-1$ representing the vectors
of admissible bounded functionals of positive orders through $D$,
modulo the noise scale times integral vectors. Start with $a=s+1$ and choose each next width $h$ so that
\begin{equation}\label{eq:growth}
       h>2a,\qquad
       \left(2+\binom{\cR(h)+da}{da}\right)^{L(a)}<2^{h-a}.
\end{equation}
This is possible since $\cR(h)$ is polynomial in $h$. In fact it is
exactly the function used in the library at $d=4$. The fixed widths
and the finite precision partition can therefore be used unchanged.
Neither the values of the presentation parameters nor their valuations
are inputs to the search.

\lead{Final comparison.}
The remaining transfer, selection and complementary-cube arguments
of~\cite[Sections 7--11]{Matoya} use the valuation comparisons, the
translation rule $\tau$, the degree bounds and the preceding
representative estimate. In the formal interface this dependence is
explicit. The theorem \code{requested} in
\code{WeightedEdmonds.Search.Requests} takes an arbitrary exact
polynomial of bounded individual degree and norm at most one, agreeing
with the working polynomial to the stored precision. Its other
polynomial-specific input is a presentation of the coefficient rows
at terminal charts, together with~\eqref{eq:growth}. Taking the
true $G_u$ and Lemma~\ref{lem:rows} supplies these inputs. This
provides the auxiliary tests for the existing search with the same
bounds on their number and degree.

\lead{Computing the comparison with bounded tests.}
The numerical selection follows~\cite[Section 15.2]{Matoya}
and \code{Search.Cover} in~\cite{Library}. The auxiliary polynomials
themselves are unknown to the program. Let $B_*$ bound their number.
Enlarge the monomial lists to cover their degrees and let $H_*$ bound
the row counts of these enlarged lists. The first bound is polynomial
in the input size, and the second is constant. Maintain an anchor with
its free sets and an array of more than $B_*H_*$ auxiliary points,
initially copies of the anchor.

For a list of $h'$ rows, assign the $h'$ column positions of a full
minor to distinct array indices. Choose a subset of the positions.
In a chosen position take a coefficient column at its assigned point
with only the noise variables free. Elsewhere take a column on the
anchor chart. The comparison asks whether some such determinant
attains the minimum order on the chart. The number of assignments
and subsets is polynomial since $h'\le H_*$. These tests reduce to
finite grids and univariate determinant coefficient scans.

To find a restart try bounded-coordinate shifts of any point, including
the anchor, and replacement of one free set. The new anchor must pass
the common conditions, with no increase in ordinary scores and a
strict decrease in at least one. Reset all points to this anchor.
The sum of ordinary scores bounds the number of restarts. Between
restarts move one point, keeping the required conditions and scores,
preserving all attained comparisons and gaining another.
The grid and progress lemmas in \code{Search.Cover} guarantee a
restart or such a move until all comparisons hold and the charts
are terminal. At termination each point with the anchor's free sets
gives the anchor chart's test orders. In particular, fixing those
free variables at the point cannot lower the orders.

Here is why the comparisons suffice. Normalize the anchor rows using
a minimum-order minor. The resulting coefficient columns are integral
on the chart and at the auxiliary points. If a scalar test of the
given degree lost its leading value at $h'$ distinct points, its
normalized nonzero residue row would annihilate all coefficient
columns at these points. Yet the comparison assigning all positions
to these points gives an invertible matrix after reduction, a
contradiction. This proves the claim at level $P$. For a lower level,
use a Hasse derivative realizing the minimum in the formula above.
Thus each auxiliary test excludes fewer than $H_*$ points. Some point
meets every test simultaneously. Its existence gives~\eqref{eq:goal}
at the anchor by~\cite[Section 11]{Matoya}. The program certified by
\code{UValueSearch.chooseSetting} returns the anchor and its free
sets. It need not identify the auxiliary point.
\end{proof}

\Needspace{8\baselineskip}
\section{Changing weights and returning the cycle}\label{sec:update}

\subsection{One digit}

Start with $u=0$, $\mu=0$ and precision $P_0=md+1$. Read the weights
of Section~\ref{sec:reduction} from the most significant bit, allowing
leading zeros. At the beginning of a round double $u,\mu,P$ and
replace $t$ by $t^2$ in the layers. The regularity schedule is
preserved by stretching as in Section~\ref{sec:regular}. Sweep through
the coordinates, processing a digit $\epsilon\in\{0,1\}$ at coordinate
$i$. Define
\[
 L(t,z)=G_u(t,z_1,\ldots,t^\epsilon z_i,\ldots,z_m),
             \qquad a=\nu L .
\]
Each monomial shifts by an integer in $[0,d]$. Distinct $z$-monomials
remain distinct, so $0\le a\le d$. Thus
\begin{equation}\label{eq:step}
 u'=u+\epsilon e_i,\qquad \mu'=\mu+a,\qquad
 G_{u'}=t^{-a}L,\qquad P'=P-a.
\end{equation}
The discarded layers do not affect $L$ below $P$. Before a digit
$P>d$, and at the end of the sweep $P\ge 2P_0-md>P_0$.
Cut the precision to $P_0$ and begin the next round. A length routine
on $n$ vertices may use $n+1$ rounds since $n+1<2^{n+1}$.

\subsection{Reading the loss and building the next table}

For each $s$-block $S$ take $A=S\cup\{i\}$. The table of
$L(t,z+y_S)$ is an integral polynomial map $\Phi$ of $Z_A(z)$.
In the displacement polynomial for $A$ substitute $D-z_i$ for the
displacement at $i$, with $D$ an indeterminate. Multiply $[D^j]$ by
$t^{\epsilon j}$. Finally put $D=z_i+y_i$ if $i\in S$ and $D=z_i$
otherwise. This explains the raw coordinate in the observation.
With $A=\{i\}$ the same construction gives $L$ itself.

Use Proposition~\ref{prop:search}. For the singleton observation, noise
of order $P$ cannot change $a<P$. Equality~\eqref{eq:goal} therefore
gives the exact minimum order on a bounded chart. One can simply try
all choices of at most $r(s+1)$ free labels at the returned point and
all assignments from a sufficiently large grid. The leading coefficient
on a successful chart is a nonzero polynomial of degree at most $md$.
No trial can attain a smaller order. The minimum of the observed orders
therefore gives $a$, with no need to know the successful free set.

For a general integral map $\Phi$ with $Z'=t^{-a}\Phi(Z)$ integral
we have
\begin{equation}\label{eq:transport}
 \nu f(Z'+t^{P'}V)
   =\nu f\big(t^{-a}\Phi(Z+t^PU)+t^{P'}V\big).
\end{equation}
Translate $V$ by $t^{-P}(\Phi(Z+t^PU)-\Phi(Z))$, an integral vector
independent of $V$. Each coefficient in $V$ gives a test in~\eqref{eq:goal}.
For tests over $k(\pi)$, write $f=\sum_{j<b}\pi^j f_j$ with $f_j$ over
$k(t)$. After substitution at integer precision $P$ the nonzero summands
have distinct orders modulo one. Taking minima transfers equality.
The Hasse formula handles lower levels, including precision cuts.
In particular, the orders and rank conditions of~\eqref{eq:noise}
for the new table are attained generically on their respective charts.
To check this, insert the extra noise $t^{P'}V$ in the new table.
At any required level $q\le P'$ it translates $U$ by
$t^{P'-q}V$. The reference orders transfer coefficient by coefficient
by~\eqref{eq:transport}. After normalization every differential entry
is integral, and the translation is an invertible operation on the
coefficient rows, also after reduction. A nonzero full column minor
on the unrestricted tuple exists by Lemma~\ref{lem:open}. Some such
minor after noise insertion has order zero, and this order transfers
as a polynomial test to the chart. Undoing the translation preserves
the rank there. This argument also covers the endpoint $q=P'$.

For each block and level the bounded-coordinate grid trials therefore
include a successful point. The reference orders are the minima on
that list. Fix the lift given by the truncated layers for all these tests.
For each block and level scan for one joint witness, the
product of a full minor and one leading coefficient per equation,
nonzero at a successful point. Merge the trial points one by one.
On the line joining two points preserve every joint witness nonzero
at either endpoint. Their product is nonzero on the line, so a grid
side greater than the sum of their degrees suffices. Finally replace
each coordinate by a grid element while preserving all witnesses by
the same root bound. This resets the height bound in every round.

Compute the new sparse table there from the old evaluator, the
substitution above and~\eqref{eq:step}, using interpolation in the
bounded displacement sets. A cut uses the corresponding restriction
of the layers. The old table answers every query until its successor
has been constructed. This prevents a recursive chain of evaluation
costs across digits.

\subsection{Padding and deletion}

For a graph on $n$ vertices adjoin $s+3$ isolated vertices and use
the weights and precision appropriate to the padded order. An allowed
permutation fixes all the new vertices. Restricting to the old vertices
and extending by fixed points preserve sign and support size. Cap
the resulting length at $n+1$. Proposition~\ref{prop:min} then
computes $L(G)$ for every $n$, including zero and one.

To return the actual edges use the following procedure. Here
$\operatorname{Length}$ denotes the program just described.
\begin{enumerate}
\item Set $H=G$ and $b=\operatorname{Length}(G)$.
\item Visit all $n^2$ entries in row order. At $(i,j)$ form $H'$
by clearing that entry. If $\operatorname{Length}(H')=b$, set $H=H'$.
\item Return $H$.
\end{enumerate}
The length stays equal to $b$. In the absence case every deletion
succeeds. Otherwise take any shortest cycle in the final $H$.
An edge outside it could have been removed when visited because
the final cycle was already present then, while deletion cannot
decrease the minimum. Hence every remaining edge is in this cycle.
The returned Boolean matrix records exactly one shortest simple
even directed cycle.

\subsection{The complete length routine}

The pseudocode groups operations by the proofs above. The underlying
program can recompute intermediate quantities, with each use charged.
Here $N$ is the padded order, and a state $S$ contains the minimum,
the precision, the numerical center and the sparse table. A search
uses the evaluator built from its input state. The subsequent probes,
consolidation and tabulation finish before that state is discarded.

\begin{center}
\setlength{\fboxsep}{8pt}
\fcolorbox{MSRule}{MSAccent!3}{\begin{minipage}{.92\linewidth}
\small
\textbf{Length}$(G)$\par\smallskip
\begin{tabbing}
\qquad\=\qquad\=\qquad\=\kill
$N\gets n+s+3$. Pad $G$ with isolated vertices to order $N$.\\
$m\gets 2N^2$, $P_0\gets md+1$. Form the weights $w$ of Section~\ref{sec:reduction}.\\
$S\gets$ the state at weight zero and precision $P_0$ from Proposition~\ref{prop:start}.\\
\textbf{for} $b=N,N-1,\ldots,0$ \textbf{do}\\
\>Double the minimum and precision of $S$ and insert zero odd layers.\\
\>\textbf{for} $i=1,\ldots,m$ \textbf{do}\\
\>\>$\epsilon\gets$ bit $b$ of $w_i$, with bit zero the least significant.\\
\>\>$x\gets$ common-center search from $S$ (Proposition~\ref{prop:search}).\\
\>\>Read $a$ from the singleton probes about $x$.\\
\>\>Use the block probes about $x$ to find the orders for~\eqref{eq:step}.\\
\>\>Consolidate the successful probes and reset the center to the grid.\\
\>\>$S\gets$ the state of~\eqref{eq:step} tabulated at this center.\\
\>\textbf{end for}\\
\>Search from $S$, lower the precision to $P_0$ and rebuild the state.\\
\textbf{end for}\\
\textbf{return} $\min\{n+1,\mu(S)\}$.
\end{tabbing}
\end{minipage}}
\end{center}

The value of the current weight vector can be recovered from the input,
the round and the position in the sweep. The coefficient support,
an exact polynomial lift, the presentation parameters and the
unrestricted values in~\eqref{eq:goal} are used only in the proof.

\section{Cost and sizes of intermediate values}\label{sec:cost}

\subsection{Primitive operations}

We use the unit-cost arithmetic and comparison model of~\cite{Library}.
A program is built from scalar primitives, sequential composition,
pairing, conditional choice, array tabulation and bounded iteration.
Only zero and one are scalar constants. An array or tuple can be
passed by reference. An array is constructed by computing and storing
each entry. Access reads one entry after checking the index. In
particular there is no primitive for equality of two arrays, or for
minimizing over a set. A conditional runs its selected branch.

The interpreter records primitive events. For example, binary
arithmetic charges the two operand projections and the scalar operation.
A lookup charges two projections, a length read, a comparison, a
branch and one read or default output. Natural subtraction includes a
comparison and branch to handle saturation at zero. Inversion tests for zero and
branches before taking a genuine inverse or returning zero. The same
run gives the answer and the number of events. Formal measures used
to bound the sizes of values have no influence on the computation.

\subsection{Composite operations}

Each requested matrix product entry uses a dot product, with a loop
over the common index. The
determinant procedure in~\cite{Library} starts from an invertible
matrix and replaces columns, testing pivots and maintaining its
inverse. For a replacement by $v$ at $i$ with old inverse $U$, the
determinant multiplier is $(Uv)_i$. For a nonzero multiplier the
new inverse has entries
\[
       U_{ab}-\frac{(Uv)_a-\mathbf1_{a=i}}{(Uv)_i}U_{ib}.
\]
This formula uses scalar dot products and a quotient. Each pivot
scan has linearly many candidates, and there are linearly many column
steps. The same routine handles zero pivots and column additions.
An adjugate entry is one row-replacement determinant. Thus evaluations of
\eqref{eq:F} and~\eqref{eq:frame}, with $O(n^4)$ marked pairs, take
polynomially many scalar operations. Linear systems in the local
tests have dimensions bounded by constants. Their minors, pivots
and solutions can be found by scalar scans and determinants.

For fixed width $h$, enumeration with repetitions and a dummy label
uses $O_h((m+1)^h)$ tuples and index tests. A grid of polynomial side
on a bounded number of coordinates has polynomial size. One-dimensional
interpolation uses products and sums indexed by the nodes. For a
bounded number of free variables it is iterated by coordinate.
The number of layers is $O(md)$, or polynomially many after
stretching. One dense convolution pass on two lists of length $l$ tests
$O(l^2)$ coefficient pairs with zero padding. The search widths and
test degrees are fixed before the input, so all required tables
and prescribed minors are obtained by polynomially many of
these operations. The score argument in Proposition~\ref{prop:search}
bounds the number of searches and restarts. Each of the $N+1$ rounds
has $2N^2$ digit updates and one cut. The deletion loop stores the
original target length alongside the current matrix. It makes one
length comparison for each of the $n^2$ entries.

\subsection{From rational functions to scalar events}

The infinite field $k=\F_2(\zeta)$ is realized by pairs of dense
polynomial arrays with a reduced monic denominator. Distinct powers
of $\zeta$ give grids of polynomial size and polynomial degree.
The realization of~\cite{Library} implements coefficient operations,
convolution, division with remainder and gcd normalization by loops.
Thus a rational-function operation costs polynomially many binary
field and index operations when the input degrees are polynomial.
The valued field used in proving~\eqref{eq:goal} supplies no primitive.

Here a height bound must persist through all updates. To see the
additional estimate needed for $F$, suppose the stored center coordinates
have numerator and denominator degrees at most $b$. A product $z$ of
their denominators has degree at most $mb$, as do the cleared coordinates.
For any weight layer and any displacement coefficient, multiply the
translated coefficient by $z^{md}$. Each monomial in the selected
layer gives a sum of products with at most $md$ factors from the
cleared coordinates and $z$, padding by $z$ as needed. All original
coefficients are binary. Hence the numerator and denominator degrees
are polynomial in $m,d,b$, independently of the number of monomials
or the weight vector. The formal proof uses the coarser bounds
$(d+1)^m$ choices of monomial and $2^{md}$ choices of factors, with
only their logarithms entering the sum bound. These expansions are
used solely to bound the sizes of stored values.

Apply this estimate also at every partial move
$x+\lambda\sum_{j\le i}(y_j-x_j)e_j$ in the evaluator. Each coordinate
uses a bounded number of sums and products of entries of $x,y$ and
the grid scalar $\lambda$, so the same polynomial bound applies
uniformly to the intermediate tables. Within a stage the programs
of~\cite{Library} bound temporary degrees in terms of array sizes and
starting heights. For elimination use minors after common denominator
clearing. Consolidation returns the center to the grid, bounding the
next table directly from $F$ in every round. During a merge,
$a+\lambda(b-a)$ needs only the product of the two denominators
when the grid scalar $\lambda$ is a power of $\zeta$. Its height is
at most the sum of the two input heights and the degree of $\lambda$.
Merging one fresh probe at a time therefore gives an additive bound
before the grid reset. The padded weights use $N+1$ binary digits.
The bounds include signs, indices and integer variables.

For a realization over $\Q$, encode each binary coefficient by $0$
or $1$. Multiplication and nonzero inversion agree on these bits.
For binary addition or subtraction take the rational difference,
test it for zero, and return zero or one accordingly. This introduces
at most the extra rational scalar $-1$. Negation preserves a bit.
By induction over the program, including tabulation and iteration,
this transformation multiplies the operation bound by at most three
and replaces the previous peak scalar size $b'$ by at most
$\max\{3,b'\}$. Array lengths, indices and signed integers are counted
as well. In this convention a rational uses the signed bit length of
its reduced numerator plus the bit length of its positive denominator.
No list of coefficients is packed into one integer.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:start} initializes the regular table.
Proposition~\ref{prop:search} and~\eqref{eq:transport} maintain it
through every step of binary scaling. Equation~\eqref{eq:step} gives
the exact minimum at the final weight. By Proposition~\ref{prop:min}
and padding this computes the required length. The deletion procedure
returns the stipulated matrix. Each part is a composition of the
costed programs just described. Combining their polynomial bounds,
including the constant overhead for rational simulation, gives a
single exponent $c$ independent of $n,G$. The dense input has length
$n^2$ plus the bit length of $n$, which is at least $n$ in total.
The same conclusion therefore holds with polynomial bounds in the
input length.
\end{proof}

\lead{Bit computation.}
An ordinary polynomial-time simulation follows as well. Keep pairs
and arrays by reference. Each creation of a pair and each array
entry written requires only a constant number of references and
is charged in the program. Thus the input and the execution together
need at most polynomially many cells, even with shared subarrays.
All indices, integers and rational numbers have polynomial bit length.
Elementary arithmetic and even sequential scans for access then take
polynomial bit time. This corollary is separate from the formal
arithmetic-model statement.

\section{Formal verification}\label{sec:verification}

The companion Lean 4 development uses the library
\code{weighted-edmonds} in the same repository~\cite{Library}.
The main declaration is
\[
        \code{SEDC.shortest_even_directed_cycle}.
\]
Its quantifiers place a single program and exponent before the order
and the graph. The input is a pair of the order and an array of rows
of Boolean flags. The predicate \code{SEDC.Solves} requires either
absence and the empty graph, or the exact moved edges of an allowed
single cycle of minimum positive even support size. A nontrivial
one-orbit permutation encodes a simple cycle up to cyclic rotation.
The theorem equates an all-zero output with the absence of a
duplicate-free even cycle list including its closing arc. It relates
the power bound to the dense input length. The independent audit uses
\code{Solves.sequence} to express optimality in vertex-list form.

For the run $r$ of the rational program, the theorem gives the output
predicate, a bound on the length of $r$'s event list, and the bit
bound on the output and on the argument and result of every event.
It also proves that the output and the event count agree with the
program interpreter for every auxiliary choice of the scalar size
measure. Recorded inversions have nonzero arguments and actual array
reads are in range. The statement is a program existence theorem.
Its fixed constants may be chosen by classical reasoning independently
of the input. It does not provide an optimized executable or a numerical
value of $c$.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.41\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{}}
\toprule
Argument & Principal modules under \code{SEDC}\\
\midrule
Graph specification and recovery &
\code{Graph}, \code{GraphRecovery}, \code{GraphPadding}\\
Inversion sum and minimum &
\code{Parity}, \code{Jacobi}, \code{Valuation}\\
Common parameters and equations &
\code{Chart}, \code{Restriction}, \code{ChartDegree}, \code{ChartCount}, \code{Equations}\\
Exact and specialized tables &
\code{Translated}, \code{ExactLift}, \code{Presentation}\\
Initial center and its cost &
\code{Frame}, \code{Initial}, \code{InitialCostStart}\\
Search and scaling &
\code{Search}, \code{Solver}, \code{Algorithm}\\
Heights and implementation &
\code{ComputeBound}, \code{ComputeReload}, \code{GraphCost}, \code{GraphSimulation}, \code{GraphAlgorithm}\\
\bottomrule
\end{tabular}
\end{center}

\lead{Reproducibility.}
In the directory \code{shortest-even-directed-cycle} run
\code{lake build} followed by \code{bash scripts/verify.sh --replay}.
The verification checks the axioms and replays the project declarations.
It also checks which results from~\cite{Library} occur in the proof.
In particular, \code{WSlope.Global.canonical_centers} gives the open set in
Lemma~\ref{lem:open} from the exact lifts. The search uses
\code{requested} and \code{UValueSearch.chooseSetting} as described
in Section~\ref{sec:search}. The theorem \code{UCost.RCost.Protocol.execute}
assembles the costed program for the scaling steps. The interpretation of
the model, the match between the formal definition and the intended
problem, and the exposition here remain matters for independent review.

\lead{Attribution and preparation.}
Sections~\ref{sec:regular}--\ref{sec:update} adapt the common-center
and precision arguments of~\cite{Matoya} to the polynomial
\eqref{eq:F}. OpenAI Codex was used extensively in developing the
mathematical argument, preparing the Lean formalization, and drafting
and revising the manuscript.

\end{document}